\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=6.12in,height=8.87in,headheight=14pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,enumitem}
\definecolor{linkink}{HTML}{194867}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink,
 pdfauthor={Saman Farhat},pdftitle={Proximity for matroid bases with several group labelings},
 pdfsubject={Avoiding simultaneous forbidden sums in finite matroids}]{hyperref}
\usepackage{bookmark}
\setlist{itemsep=3pt,topsep=4pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\spanZ}{\operatorname{span}_{\mathbb Z}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\upper}{D}
\newcommand{\newbound}{2^{3k^2+2k}(k!)^2}
\newcommand{\best}{d_*}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Proximity for matroid bases with group labelings}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Proximity for matroid bases with several group labelings},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Proximity for matroid bases with several group labelings}{Saman Farhat}

\begin{abstract}
Each element of a finite matroid carries \(k\) labels in possibly
different abelian groups. For each labeling we forbid one value of
the label sum on a basis, and call a basis \emph{feasible} if it
avoids all the forbidden values. If a feasible basis exists, we prove
that every basis can be made feasible by replacing at most
\(\newbound-1\) elements. This answers the multi-labeled proximity
conjecture of Garamv\"olgyi, Mizutani, Oki, Schwarcz and Yamaguchi,
which asks for a computable bound depending on \(k\) alone. Whether
the proposed sharp bound \(2^k-1\) always suffices remains open.
The proof reduces the problem to two disjoint bases, only one of
which is feasible. We then find either a consecutive block of exchanges
that avoids all forbidden sums, or enough freedom to choose which
elements leave the basis and which enter it, in that order.
A finite test using integer spans of basis incidence vectors shows
that the best bound of this kind is computable, and that it is
unchanged if each group is required to be cyclic of prime-power order
with zero forbidden.
\end{abstract}
\section{How far away is a feasible basis?}\label{sec:problem}

Suppose we have chosen a spanning tree of a connected graph. Each edge
carries several integer labels. We want the sum of the first labels to
be even and the sum of the second labels to avoid a particular residue
modulo four. If some tree satisfies both conditions, how many edges
of the chosen tree might we have to replace? More generally, can the
number of replacements be bounded in terms of the number of conditions
alone? We prove that it can. Our bound is explicit, but it lies far
above the known lower bound.

We work with finite matroids. A \emph{matroid} \(M\) on a finite set
\(E\) specifies a nonempty family of \emph{independent} sets, closed
under taking subsets. It also satisfies the \emph{augmentation axiom}:
if \(I,J\) are independent and \(|I|<|J|\), some element of
\(J\setminus I\) can be added to \(I\) while keeping it independent.
A \emph{basis} is a maximal independent set. All bases have the same
size, the \emph{rank} of \(M\). In the cycle matroid of a connected
graph, the independent sets are forests and the bases are spanning
trees.

Take an integer \(k\ge1\), and for every integer \(t\ge0\) write
\([t]=\{1,\ldots,t\}\). For each \(i\in[k]\), take an abelian group
\(G_i\), written additively, a \emph{labeling} \(\psi_i:E\to G_i\),
and a \emph{forbidden value} \(f_i\in G_i\). For \(S\subseteq E\)
write \(\psi_i(S)=\sum_{e\in S}\psi_i(e)\). A basis \(B\) is
\emph{feasible} if it satisfies all \(k\) \emph{constraints}
\(\psi_i(B)\ne f_i\). A finite matroid equipped with \(k\) labelings
and forbidden values is an \emph{instance}. We call \(i\), or the
labeling \(\psi_i\), a \emph{coordinate}, as if the \(k\) labelings
formed one map into the product group \(\prod_{i=1}^kG_i\).

The \emph{distance} between two bases is
\[
             \dist(A,B)=|A\setminus B|=|B\setminus A|.
\]
It counts the elements of \(A\) that must be replaced to obtain
\(B\). Basis exchange allows these replacements to be made one at a
time: if \(A\) and \(B\) are bases and \(a\in A\setminus B\), then
\(A-a+b\) is a basis for some \(b\in B\setminus A\), by
augmentation. Here \(A-a+b\) means \((A\setminus\{a\})\cup\{b\}\),
and we omit braces around single elements throughout. Feasibility is
required only at the end.

\subsection{Two conditions can force three replacements}

The constraints interfere, so \(k\) replacements need not suffice for
\(k\) constraints. To see this, split six elements into two triples
\(A\) and \(B\), and take all subsets of size at most three to be
independent. This is the uniform matroid of rank three on six
elements, in which every three-element set is a basis. Take \(k=2\)
with the groups \(\Z/2\Z\) and \(\Z/4\Z\). In both labelings give the
elements of \(A\) label \(1\) and those of \(B\) label \(0\). Forbid
\(1\) in \(\Z/2\Z\) and \(2\) in \(\Z/4\Z\). For a basis \(T\) both
sums are determined by \(q=|T\cap A|\), the number of elements
retained from \(A\).
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Elements of \(A\) retained, \(q\)&3&2&1&0\\
\midrule
Sum modulo \(2\)&1&0&1&0\\
Sum modulo \(4\)&3&2&1&0\\
Forbidden sum attained&first&second&first&neither\\
\bottomrule
\end{tabular}
\end{center}
Only \(B\) is feasible. Replacing one element of \(A\) fixes the
parity and makes the other sum forbidden. In this example we must
replace all three elements.

In general, let \(\best(k)\) be the least universal upper bound on the
distance from a starting basis to a nearest feasible basis, where
only instances with at least one feasible basis are considered. We
also call it the optimal universal bound. Allow \(\best(k)=\infty\)
if no finite bound exists.

\begin{theorem}\label{th:main}
Let \(M\) be a finite matroid with \(k\ge1\) labelings as above, and
suppose \(M\) has a feasible basis. For every basis \(A\) there is a
feasible basis \(B\) with
\[
       |A\setminus B|\le \upper(k),\qquad
       \upper(k)=\newbound-1 .
\]
The groups may be infinite and the labelings may repeat.
\end{theorem}

Theorem~\ref{th:main} answers Conjecture~1.6 of Garamv\"olgyi,
Mizutani, Oki, Schwarcz and Yamaguchi \cite{GMO}, the multi-labeled
proximity conjecture. The conjecture asks for a computable function
of \(k\) alone. With no constraints take \(\upper(0)=0\). The theorem
has two algorithmic consequences, proved in
Section~\ref{sec:optimal}. For fixed \(k\), a feasible basis within
distance \(\upper(k)\) of a given basis can be found with a number of
independence tests and group operations that is polynomial for fixed
\(k\). The optimal universal bound \(\best(k)\) is itself computable,
by a finite test on matroids that does not involve the groups.

Together with a lower bound of Garamv\"olgyi et al.\
\cite[Example~5.1]{GMO}, the theorem gives
\begin{equation}\label{eq:bounds}
                 2^k-1\le \best(k)\le \upper(k).
\end{equation}
Their Question~6.2 asks whether this lower bound is always sharp. We
do not decide this. Here is the lower bound in a version using only
finite cyclic groups. Take two disjoint sets \(A,B\) of size
\(r=2^k-1\) and let every \(r\)-subset of their union be a basis. In
group \(\Z/2^i\Z\) give \(A\) label \(1\), give \(B\) label \(0\), and
forbid \(2^{i-1}\). For each \(1\le q\le r\) there is a unique
\(i\in[k]\) for which \(q=2^{i-1}u\) with \(u\) odd: \(i-1\) is the
number of factors \(2\) in \(q\), and \(i\le k\) because \(q<2^k\). A
basis retaining \(q\) elements of \(A\) has sum \(q\) in group \(i\),
and \(q\equiv2^{i-1}\pmod{2^i}\). It therefore fails constraint \(i\).
Again \(B\) alone is feasible, and \(A\) is at distance \(r\) from it.

\subsection{Relation to earlier results}

The upper bound in the first version of this paper \cite{Vone} was
\(2^k(2k\,4^k)^{2k}-1\). Two changes in the proof lower it. We track
how many coordinates have become constant on both bases, and we use
duality to choose which basis to vary first. For \(k=3\) these changes
bring the upper bound down to \(309{,}237{,}645{,}311\), still far
from seven.

Garamv\"olgyi et al.\ proved \(\best(2)=3\) and gave bounds for several
classes of matroids, including sparse paving matroids and matroids
representable over a fixed finite field, that is, matroids given by a
matrix over that field \cite[Theorem~5.5 and Corollary~5.11]{GMO}.
They also considered the matroids with the following property,
called subsequence-interchangeable base orderability, or SIBO: for
any two bases \(B_1,B_2\), the elements of \(B_1\setminus B_2\) and
\(B_2\setminus B_1\) can be ordered as \(x_1,\ldots,x_d\) and
\(y_1,\ldots,y_d\) so that exchanging \(x_i,\ldots,x_j\) for
\(y_i,\ldots,y_j\) gives a basis for every \(i\le j\). Matroids with
this property are called SIBO matroids.

Chen \cite{Chen} reports the sharp bound \(2^k-1\) for matroids
representable over arbitrary fields and for SIBO matroids, as a
special case of a theorem allowing a finite set \(F_i\) of forbidden
values in each coordinate. The bound there is
\(\prod_i(|F_i|+1)-1\). Bhardwaj \cite[Corollary~7.3]{Bhardwaj}
gives a weighted simultaneous result for matroids representable in
characteristic \(p\) with labels in elementary abelian \(p\)-groups,
which are vector spaces over the field with \(p\) elements: with
costs on the elements, every minimum-cost basis is within \(\ell\)
exchanges of a minimum-cost feasible basis, where \(\ell\) is the
number of labelings and each has one forbidden value.

For a single labeling into a group \(G\), with a finite forbidden set
\(F\subseteq G\), H\"orsch et al.\ \cite{HIM} formulated the proximity
conjecture: every basis is within \(|F|\) exchanges of a basis whose
label sum avoids \(F\), provided one exists. Liu, Oki and Xu \cite{LOX}
prove the conjecture, even with costs on the elements: provided a
basis avoiding \(F\) exists, every minimum-cost basis is within
\(|F|\) exchanges of a minimum-cost basis avoiding \(F\). The bound
is sharp. The distinction matters here. In the product
group \(\prod_{i=1}^k G_i\) the \(k\) labelings form a single
labeling, but its forbidden sums form a union of sets of the form
\(\{g:g_i=f_i\}\). Their sizes can be arbitrarily large or infinite
for a fixed number of coordinates. Our bound applies to arbitrary
finite matroids with no assumption on representability. We make no
assertion about costs.

\subsection{Idea of the proof}

The proof is by contradiction. Choose a feasible basis \(B\) nearest
to \(A\). After removing the common elements and discarding everything
outside the pair, we obtain two disjoint bases of size \(\dist(A,B)\).
Now \(B\) is the only feasible basis. If the distance exceeds
\(\upper(k)\), we can pass to a smaller pair in which, on each of the
two bases, every labeling is either constant or takes each value on
very few elements. Uniqueness survives this reduction.

After using duality to choose which of the two bases to call \(B\),
we try to put some elements of \(A\) back into \(B\).
If many elements of \(B\) have few possible replacements, we can
find a list of exchanges for which every subset works. A matrix rank
argument selects an interval of the list that avoids all forbidden
sums. Otherwise many elements of \(B\) have many possible
replacements. We use these choices twice, first to vary what leaves
\(B\) and then to vary what enters. The second choice preserves all
constraints settled by the first. Either outcome produces a second
feasible basis. Section~\ref{sec:reduce} makes the two reductions
precise.

\section{Two reductions}\label{sec:reduce}

\subsection{An interval avoiding prescribed sums}

Suppose a list of possible changes to a basis is available. Record the
change in its label sums caused by the \(j\)th change as a vector
\(g_j\) in the product group. If all consecutive intervals of changes
can be made, the following lemma gives the exact length of list
needed to guarantee a useful interval, one whose total change avoids
every forbidden value. Garamv\"olgyi et al.\ \cite[Lemma~5.2]{GMO} use
the same interval problem with a factorial bound. For an application
to SIBO matroids, the resulting sharp proximity bound is also given by
Chen \cite{Chen}. The matrix proof below treats one forbidden value
in each group and uses the same type of matrix argument as
Chen~\cite[Lemmas~4.3 and~6.3, version~2]{Chen}.

\begin{lemma}\label{lem:interval}
Let \(c\ge0\) and \(m=2^c\). Let \(g_1,\ldots,g_m\) belong to a product
of \(c\) abelian groups \(G_i\), and write \(g_{j,i}\) for coordinate
\(i\) of \(g_j\). Choose \(h_i\ne0\) in each \(G_i\). Then there are
indices \(0\le u<v\le m\) such that
\[
               \sum_{j=u+1}^{v} g_{j,i}\ne h_i
                 \qquad\text{for every }i\in[c].
\]
\end{lemma}
\begin{proof}
Suppose no such indices exist, so that every nonempty interval
attains at least one forbidden sum. For \(c=0\) this is impossible:
there are no forbidden values, and the single interval \(u=0<v=1\)
works. So let \(c\ge1\). Put \(p_0=0\) and \(p_v=g_1+\cdots+g_v\),
and write \(p_{v,i}\) for coordinate \(i\) of \(p_v\). Then
\(\sum_{j=u+1}^{v}g_{j,i}=p_{v,i}-p_{u,i}\).

For each \(i\) work in the subgroup of \(G_i\) generated by
\(h_i,g_{1,i},\ldots,g_{m,i}\). It admits a homomorphism \(\chi_i\) to
the multiplicative group of nonzero complex numbers with
\(\chi_i(h_i)\ne1\). Indeed, a finitely generated abelian group is a
direct sum of cyclic groups. Project onto a factor on which \(h_i\) is
nonzero. Map a generator to a primitive root of unity of the
appropriate order for a finite factor, or to \(2\) for an infinite
cyclic factor.

Consider the complex matrix \(T\) with rows and columns indexed by
\(0,\ldots,m\) and entries
\[
       T_{uv}=\prod_{i=1}^{c}
          \bigl(\chi_i(p_{v,i}-p_{u,i})-\chi_i(h_i)\bigr).
\]
If \(u<v\), then \(p_{v,i}-p_{u,i}=h_i\) for some \(i\), so
\(T_{uv}=0\). Each diagonal entry equals
\(\prod_i(1-\chi_i(h_i))\ne0\). So \(T\) is triangular with nonzero
diagonal entries and has rank \(m+1\).

On the other hand, expand the product in \(T_{uv}\) and group the
terms by the set \(I\subseteq[c]\) of coordinates that contribute the
factor \(\chi_i(p_{v,i}-p_{u,i})\). The summand for \(I\) has entries
\[
 \left(\prod_{i\notin I}(-\chi_i(h_i))\right)
 \left(\prod_{i\in I}\chi_i(p_{u,i})^{-1}\right)
 \left(\prod_{i\in I}\chi_i(p_{v,i})\right).
\]
This is a scalar times a function of \(u\) times a function of \(v\),
so its rank is at most one. There are only \(2^c=m\) summands. Hence
\(T\) has rank at most \(m\), a contradiction.
\end{proof}

For \(c\ge1\) the length \(2^c\) cannot be reduced. Take \(2^c-1\)
copies of \((1,\ldots,1)\), with the groups and forbidden values of
the lower bound construction in Section~\ref{sec:problem} and \(c\)
in place of \(k\). Every nonempty interval then has some length \(q\)
with \(1\le q\le2^c-1\), and \(q\) is forbidden in one coordinate. We
will use the lemma for an arbitrary sequence and also for \(2^c\)
copies of one vector \(g\). In the latter case it gives a size \(s\),
\(1\le s\le2^c\), such that \(s g_i\ne h_i\) for all \(i\).

\subsection{Keeping the feasible basis unique}

For a single labeling, a reduction to two complementary bases, that
is, disjoint bases whose union is the ground set, with one of them
uniquely feasible, appears in \cite[Lemma~2.3]{GMO}. Throughout, a
basis is \emph{uniquely feasible} if it is the only feasible basis of
the current matroid, and the two bases of a disjoint pair are the two
\emph{sides}. We need a version of the reduction that also lets us
prescribe which elements to keep on one side.

The \emph{restriction} of a matroid to a
set \(X\) is the matroid on \(X\) whose independent sets are the
independent subsets of \(X\). To \emph{contract} an independent set
\(C\) means to remove it and to declare a set \(T\) of the remaining
elements independent precisely when \(T\cup C\) is independent in the
original matroid. A matroid obtained from \(M\) by a sequence of
restrictions and contractions is a \emph{minor} of \(M\). We use only
restrictions to sets that still contain a basis of the current
matroid, so the rank is retained.

When we contract \(C\), replace each forbidden value \(f_i\) by
\(f_i'=f_i-\psi_i(C)\), and call the resulting constraints the
\emph{adjusted} constraints. A basis \(T\) of the smaller matroid is
then feasible exactly when its \emph{lift} \(T\cup C\) is feasible.
In particular, if \(C\subseteq B\) and \(B'=B\setminus C\), then
\begin{equation}\label{eq:invariance}
             f_i'-\psi_i(B')=f_i-\psi_i(B).
\end{equation}

\begin{lemma}\label{lem:unique}
Let \(B\) be a nearest feasible basis to \(A\) in a matroid \(M\), at
distance \(n>0\). Then \(M\) has a minor of rank \(n\) whose ground
set is the disjoint union of the bases \(A\setminus B\) and
\(B\setminus A\), and \(B\setminus A\) is uniquely feasible under the
adjusted constraints.

Moreover, let \(A,B\) be disjoint bases whose union is the ground set,
and let \(B\) be the only feasible basis. For every nonempty
\(A'\subseteq A\) there is a nonempty \(B'\subseteq B\) with
\(|B'|=|A'|\), and for every nonempty \(B'\subseteq B\) there is a
nonempty \(A'\subseteq A\) with \(|A'|=|B'|\), such that in both cases
the following holds. After contracting \(B\setminus B'\) and
restricting to \(A'\cup B'\), the sets \(A'\) and \(B'\) are bases, and
\(B'\) is uniquely feasible under the adjusted constraints.
\end{lemma}
\begin{proof}
Restrict to \(A\cup B\) and then contract \(C=A\cap B\). The
restriction keeps every basis contained in \(A\cup B\), so \(A\) and
\(B\) remain bases with the same feasibility. After the contraction
the two remaining bases \(A\setminus B\) and \(B\setminus A\) are
disjoint, have size \(n\), and exhaust the ground set. Every other
basis contains an element of \(A\setminus B\). If it were feasible,
its lift would be a feasible basis containing \(C\) and at most
\(n-1\) elements of \(B\setminus A\), hence at distance at most
\(n-1\) from \(A\). This contradicts the choice of \(B\).

For the second assertion, let \(A,B\) be disjoint bases whose union
is the ground set, and let \(B\) be the only feasible basis. If
\(A'\subseteq A\) is prescribed, use augmentation to extend it to a
basis \(A'\cup C\) with \(C\subseteq B\), and put \(B'=B\setminus C\).
If \(B'\subseteq B\) is prescribed, take \(C=B\setminus B'\) and
extend \(C\) to a basis \(C\cup A'\) with \(A'\subseteq A\). In either
case \(C=B\setminus B'\), and \(|A'|=|B'|\) because \(A'\cup C\) and
\(B'\cup C=B\) are bases. Contract \(C\) and restrict to
\(A'\cup B'\). Both \(A',B'\) are bases, because \(A'\cup C\) and
\(B'\cup C=B\) are bases. Every basis \(T\) of the minor lifts to the
basis \(T\cup C\), with the same feasibility. If \(T\ne B'\), then
\(T\) contains an element of \(A'\), so \(T\cup C\ne B\), and
\(T\cup C\) is not feasible. Hence only \(B'\) is feasible.
\end{proof}

The lemma prescribes elements on one side at a time. That either side
can be prescribed is what lets us control the labelings on both sides
in Section~\ref{sec:proof}.

\section{Exchanges between two disjoint bases}\label{sec:exchanges}

Let \(A,B\) be disjoint bases of size \(n\). For sets \(X\subseteq B\)
and \(Y\subseteq A\) write
\[
                   B-X+Y=(B\setminus X)\cup Y .
\]
If \(|X|=|Y|\) and \(B-X+Y\) is a basis, we call the pair \((X,Y)\) a
\emph{valid exchange}, of \emph{size} \(|X|\). The set \(X\) is
\emph{outgoing} and \(Y\) is \emph{incoming}: the elements of \(X\)
leave \(B\) and those of \(Y\) enter it. Only the basis \(B-X+Y\) is
tested. We place no condition on \(A-Y+X\).

A valid exchange of size one is \(B-b+a\) with \(a\in A\) and
\(b\in B\). Join \(b\in B\) to \(a\in A\) when \(B-b+a\) is a basis.
We call the resulting bipartite graph the \emph{exchange graph}, and
call the elements of \(A\) joined to \(b\) the \emph{neighbors} of
\(b\), written \(N(b)\). The next two lemmas explain why both small
and large neighborhoods are useful.

\subsection{Many small neighborhoods}

We need one more notion. For an independent set \(T\), its
\emph{closure} \(\cl(T)\) consists of \(T\) and the elements that
cannot be added to \(T\) while preserving independence. No
independent subset of \(\cl(T)\) has more than \(|T|\) elements, by
augmentation. Hence if \(I\) is an independent subset of \(\cl(T)\)
of size \(|T|\), then every \(a\notin\cl(T)\) extends \(I\). Indeed,
\(T\cup\{a\}\) is independent, so augment \(I\) from \(T\cup\{a\}\).
Only \(a\) can be added: an element of \(T\setminus I\) lies in
\(\cl(T)\), and adding it would give an independent subset of
\(\cl(T)\) with more than \(|T|\) elements.

For any \(U\subseteq B\) we have
\begin{equation}\label{eq:neighbors}
                     \left|\bigcup_{b\in U}N(b)\right|\ge |U|.
\end{equation}
To see this, let \(a\in A\) lie outside the union. If
\((B\setminus U)\cup\{a\}\) were independent, we could extend it with
elements of \(B\) to a basis. That basis contains \(a\) and \(n-1\)
elements of \(B\), including all of \(B\setminus U\). So it has the
form \(B-b+a\) for some \(b\in U\), contrary to the choice of \(a\).
Thus \(a\in\cl(B\setminus U)\). The elements of \(A\) outside the
union therefore form an independent subset of \(\cl(B\setminus U)\),
and there are at most \(n-|U|\) of them.

Lemma~\ref{lem:sparse} turns this into a list of exchanges of which
any subset can be made at once.

\begin{lemma}\label{lem:sparse}
Let \(m\ge1\). Suppose at least \(n/2\) elements of \(B\) each have
at most \(n/(2m)\) neighbors. There are distinct \(b_1,\ldots,b_m\)
in \(B\) and distinct \(a_1,\ldots,a_m\) in \(A\) such that
\[
              \left(B\setminus\{b_j:j\in S\}\right)
                 \cup\{a_j:j\in S\}
                \quad\text{is a basis for every }S\subseteq[m].
\]
\end{lemma}
\begin{proof}
Let \(U\) be the set of elements of \(B\) with at most \(n/(2m)\)
neighbors, so \(|U|\ge n/2\). We choose \(m\) pairs with \(b_j\in U\)
such that
\begin{equation}\label{eq:triangle}
          a_j\in N(b_j),\qquad a_j\notin N(b_i)\quad(i<j).
\end{equation}
Suppose the first \(j-1\) pairs are chosen, where \(j\le m\). Their
neighborhoods cover at most \((j-1)n/(2m)<n/2\) elements of \(A\).
If no element of \(A\) outside this union had a neighbor in \(U\),
then \(\bigcup_{b\in U}N(b)\) would have fewer than \(n/2\le|U|\)
elements, contrary to \eqref{eq:neighbors}. So some \(a_j\) outside
the union has a neighbor \(b_j\in U\). Then \(a_j\) is new, because
\(a_i\in N(b_i)\) for \(i<j\), and \(b_j\) is new, because
\(a_j\notin N(b_i)\) for \(i<j\). This maintains \eqref{eq:triangle}.

Now fix \(S\subseteq[m]\) and make the exchanges \(b_j\mapsto a_j\),
\(j\in S\), in decreasing order of \(j\). Consider the step with
index \(i\in S\). Just before \(a_i\) is inserted, the set consists
of the elements of \(B\) not yet removed and the elements \(a_j\) with
\(j\in S\) and \(j>i\). It has \(n-1\) elements and is independent by
induction on the steps. All of it lies in \(\cl(B-b_i)\). This is
clear for the retained elements of \(B\). For \(a_j\) with \(j>i\),
\eqref{eq:triangle} gives \(a_j\notin N(b_i)\), so \(B-b_i+a_j\) is
not a basis, and \(a_j\) cannot be added to the independent set
\(B-b_i\). Since \(B-b_i\) is independent of size \(n-1\), the remark
above applies: \(a_i\notin\cl(B-b_i)\) by \eqref{eq:triangle}, so
\(a_i\) can be inserted. The resulting set is independent with \(n\)
elements, hence a basis.
\end{proof}

\subsection{Varying one side of an exchange}

For large neighborhoods we need to modify a valid exchange without
changing its size. Lemma~\ref{lem:vary} keeps one of the two sets
fixed and replaces one element of the other by a prescribed neighbor.

\begin{lemma}\label{lem:vary}
Let \((X,Y)\) be a valid exchange of size \(s\ge1\), and let
\(a\in N(b)\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(a\in Y\), then for some \(x\in X\) the exchange
\((X-x+b,Y)\) is valid and \(b\in X-x+b\).
\item If \(b\in X\), then for some \(y\in Y\) the exchange
\((X,Y-y+a)\) is valid and \(a\in Y-y+a\).
\end{enumerate}
\end{lemma}
\begin{proof}
Put \(T=B-X+Y\). In (i), if \(b\in X\) take \(x=b\), so that
\(X-x+b=X\). Otherwise \(b\in B\setminus X\), hence \(b\in T\). The
set \(T-b\) is independent and \(B-b+a\) is a basis, so augmentation
gives an element \(z\) of \((B-b+a)\setminus(T-b)\) with \((T-b)+z\)
independent. Now \(z\ne a\), because \(a\in Y\subseteq T-b\), and
\(z\notin B\setminus X\), because \(B\setminus X\subseteq T-b\). So
\(z\in X\), and with \(x=z\) the basis \((T-b)+z\) equals
\(B-(X-x+b)+Y\). It contains \(b\).

In (ii), if \(a\in Y\) take \(y=a\), so that \(Y-y+a=Y\). Otherwise
\((B\setminus X)\cup\{a\}\) is independent because it is a subset of
\(B-b+a\). Extend it to a basis by repeated augmentation from \(T\).
Each step adds an element of \(T=(B\setminus X)\cup Y\), and no
element of \(B\setminus X\) is available, so exactly \(s-1\) elements
of \(Y\) are added. Take \(y\) to be the one left out. The resulting
basis is \(B-X+(Y-y+a)\), and it contains \(a\).
\end{proof}

The two conclusions need not hold with a preassigned \(x\) or \(y\).
There are only \(s\) candidates for either one. This factor \(s\) is
what we lose each time we use the lemma.

\section{Proof of Theorem~\ref{th:main}}\label{sec:proof}

Put \(m=2^k\). Suppose a starting basis has a nearest feasible basis
at distance at least \(\upper(k)+1\). By Lemma~\ref{lem:unique} we
may work with disjoint bases \(A,B\) of that size or larger, with
\(B\) uniquely feasible. We will produce a second feasible basis.

\subsection{Restricting large label classes}

A coordinate is \emph{constant} on a side if its labeling takes one
value on every element of that basis. A \emph{label class} on a side
is the set of elements of that basis on which one coordinate takes a
given value. So a coordinate is constant on a side exactly when it has
a single label class there. Write \(n\) for the current common size of
the bases.

We want each coordinate on each side either to be constant or to have
only small label classes. How small depends on the number \(c\) of
coordinates already constant on \emph{both} sides. Those \(c\)
coordinates will be settled just by choosing the size of an exchange.
Only the other \(k-c\) coordinates can rule out individual
neighbors.

For \(0\le c<k\), set
\[
                       H_c=2m\,2^c(k-c).
\]
If \(c=k\), stop. Otherwise, whenever a coordinate has a label class
larger than \(n/H_c\) on a side where it is not constant, prescribe
that class in Lemma~\ref{lem:unique}. The coordinate is then constant
on that side. Retain the resulting pair and adjust the forbidden
values by \eqref{eq:invariance}. Recompute \(n\) and \(c\) after each
step. Stop when no such class exists.

Now we bound the loss in size. Let \(t\) be the number of pairs
consisting of a coordinate and a side on which that coordinate is
constant, out of \(2k\) such pairs. A coordinate that is constant on
a side stays constant there under restriction, so each step increases
\(t\) by at least one. Some coordinates may be constant initially,
and values of \(t\) may be skipped. Before a step, \(2c\le t\le2k-1\):
the \(c\) coordinates constant on both sides contribute \(2c\), and
\(t=2k\) would mean \(c=k\), when we have stopped.

The numbers \(H_0,\ldots,H_{k-1}\) are nondecreasing, since
\(H_{c+1}/H_c=2(k-c-1)/(k-c)\ge1\) for \(c\le k-2\). Consider a step
that starts at a given value of \(t\). Since \(2c\le t\), we have
\(H_c\le H_{\lfloor t/2\rfloor}\), and the step keeps more than a
fraction \(1/H_{\lfloor t/2\rfloor}\) of each basis. Each starting
value of \(t\) is used at most once. The initial size is at least
\(\upper(k)+1\), and after all the steps the size is still more than
\((\upper(k)+1)\big/\prod_{t=0}^{2k-1}H_{\lfloor t/2\rfloor}\), since
\begin{equation}\label{eq:budget}
 m\prod_{t=0}^{2k-1}H_{\lfloor t/2\rfloor}
  =m\prod_{c=0}^{k-1}H_c^2
  =m(2m)^{2k}\,2^{k(k-1)}(k!)^2
  =\upper(k)+1 .
\end{equation}
Hence the final size \(n\) is at least \(m\). For \(c<k\) each label
class of a coordinate that is not constant has size at most \(n/H_c\)
on its own side. The coarser estimate \(H_c\le2km^2\) in every factor
gives the bound in the first version \cite{Vone}.

\paragraph{Choosing the orientation.}
Among the \(k-c\) coordinates that are not constant on both sides,
those constant only on \(A\) and those constant only on \(B\) form
two disjoint sets. So one of the two has at most \((k-c)/2\) elements.
We arrange that this is the set of coordinates constant only on \(A\).
If it is not, pass to the dual matroid. Its bases are the complements
of the current bases, and the complements of our two bases are again
our two bases, with their roles interchanged. Keep the labelings and
replace each current forbidden value \(f_i\) by \(\psi_i(E)-f_i\),
where \(E=A\cup B\) is the current ground set. Since
\(\psi_i(E\setminus T)=\psi_i(E)-\psi_i(T)\) for a dual basis
\(E\setminus T\), the dual basis avoids the new value exactly when
\(T\) avoids \(f_i\). Thus the dual has exactly one feasible basis,
the complement \(A\) of \(B\). We rename the two sets so that the
uniquely feasible one is again called \(B\) and the other \(A\). This
interchanges the sides and leaves all label class sizes unchanged. We
fix the orientation before defining the exchange graph for the pair.

For each coordinate let
\[
                      h_i=f_i-\psi_i(B)\ne0 .
\]
The inequality holds because \(B\) is feasible. For a valid exchange
\((X,Y)\), the new basis is feasible exactly when
\begin{equation}\label{eq:avoid}
                    \psi_i(Y)-\psi_i(X)\ne h_i
                    \qquad (i\in[k]).
\end{equation}
A nonempty valid exchange satisfying \eqref{eq:avoid} contradicts
uniqueness, because \(A\) and \(B\) are disjoint: the new basis
contains an element of \(A\) and is not \(B\). So we seek such an
exchange.

\subsection{When many elements have few replacements}

Call \(b\in B\) \emph{low} if \(|N(b)|\le n/(2m)\), and \emph{high}
otherwise. If at least half the elements of \(B\) are low, take the
\(m\) pairs from Lemma~\ref{lem:sparse} and form the vectors
\[
             g_j=\bigl(\psi_i(a_j)-\psi_i(b_j)\bigr)_{i=1}^k .
\]
Here \(g_j\) is the change in the label sums caused by the exchange
\(b_j\mapsto a_j\). Lemma~\ref{lem:interval} supplies a nonempty
interval of indices whose vector sum avoids \(h_i\) in every
coordinate. Making precisely those exchanges gives a basis by
Lemma~\ref{lem:sparse}. It satisfies \eqref{eq:avoid}, a
contradiction.

\subsection{When many elements have many replacements}

More than \(n/2\) elements of \(B\) must therefore be high. We choose
the size of the exchange, the outgoing set \(X\), and the incoming
set \(Y\), in that order. Let \(C\) be the set of coordinates constant
on both sides, \(I\) the set of coordinates constant on \(A\) but not
on \(B\), and \(J\) the set of all others, which are not constant on
\(A\). Each choice settles one group of constraints.
\begin{center}
\begin{tabular}{@{}clll@{}}
\toprule
Indices & On \(A\) & On \(B\) & Choice that settles the constraint\\
\midrule
\(C\)&constant&constant&size \(s\)\\
\(I\)&constant&nonconstant&outgoing set \(X\subseteq B\)\\
\(J\)&nonconstant&arbitrary&incoming set \(Y\subseteq A\)\\
\bottomrule
\end{tabular}
\end{center}
The order matters. In a coordinate of \(I\) all labels on \(A\) are
equal, so the constraint depends on \(X\) alone, and no later choice
of \(Y\) can disturb it. A coordinate of \(J\) can be settled only by
choosing \(Y\).

\paragraph{Choose the size.}
For \(i\in C\) write \(\alpha_i\) and \(\beta_i\) for the values on
\(A\) and \(B\), respectively. An exchange of size \(s\) changes the
\(i\)th sum by \(s(\alpha_i-\beta_i)\), whatever the sets \(X\) and
\(Y\). Apply Lemma~\ref{lem:interval} to \(2^{|C|}\) copies of
\((\alpha_i-\beta_i)_{i\in C}\). This gives a size
\(1\le s\le2^{|C|}\) such that
\[
                       s(\alpha_i-\beta_i)\ne h_i
                       \qquad (i\in C).
\]
If \(C\) is empty, take \(s=1\). Every valid exchange of size \(s\)
now meets the constraints in \(C\). Such an exchange exists. Extend
any \(s\) elements of \(A\) to a basis with elements of \(B\), using
\(s\le m\le n\). If \(C=[k]\), this exchange is already feasible, a
contradiction. Thus we may assume \(c=|C|<k\) and \(s\le2^c\).

\paragraph{Choose what leaves.}
Count the edges of the exchange graph incident with high elements of
\(B\). There are more than \((n/2)(n/(2m))=n^2/(4m)\) such edges.
Since \(|A|=n\), some \(a_*\in A\) has more than \(n/(4m)\) high
neighbors. Choose any \(s\)-set \(Y_0\subseteq A\) containing
\(a_*\), and extend it with elements of \(B\) to a basis. This gives
a valid exchange \((X_0,Y_0)\).

Consider a high neighbor \(b\) of \(a_*\). Since \(a_*\in Y_0\),
Lemma~\ref{lem:vary}(i) gives an element \(x\in X_0\) for which the
exchange \((X_0-x+b,Y_0)\) is valid and \(X_0-x+b\) contains \(b\).
Call this \(x\) a \emph{witness} for \(b\). There are at most \(s\)
possible witnesses. By averaging, some fixed \(x\) is the witness for
a set of distinct high neighbors \(b\) of \(a_*\) of size strictly
greater than
\begin{equation}\label{eq:firstcount}
               \frac{n}{4ms}\ \ge\ \frac{n}{4m\,2^c}
                                  \ =\ \frac{(k-c)n}{2H_c}.
\end{equation}
Fix such an \(x\), and consider a high neighbor \(b\) witnessed by
\(x\). For \(i\in I\) write \(\alpha_i\) for the common label on
\(A\), so that \(\psi_i(Y_0)=s\alpha_i\). The basis
\(B-(X_0-x+b)+Y_0\) fails constraint \(i\) exactly when
\[
               \psi_i(b)=s\alpha_i-\psi_i(X_0-x)-h_i .
\]
With \(x\) fixed, the right side is fixed. So this excludes one label
class on \(B\) in coordinate \(i\). Coordinate \(i\) is not constant
on \(B\), so the class has size at most \(n/H_c\). By our
orientation, \(|I|\le(k-c)/2\), so at most \((k-c)n/(2H_c)\) choices
of \(b\) are excluded in total. By the strict count in
\eqref{eq:firstcount} we can choose a surviving \(b\). Put
\(X=X_0-x+b\). It contains the high element \(b\), and \((X,Y_0)\)
is valid. The constraints in \(I\) will hold for \emph{every}
incoming \(s\)-set from \(A\), since those labels are constant on
\(A\). Only the constraints in \(J\) remain.

\paragraph{Choose what enters.}
Keep \(X\) fixed and change \(Y_0\). Since \(b\in X\),
Lemma~\ref{lem:vary}(ii) gives, for each \(a\in N(b)\), a witness
\(y\in Y_0\): the exchange \((X,Y_0-y+a)\) is valid and
\(Y_0-y+a\) contains \(a\). Again there are at most \(s\) possible
witnesses. Since \(b\) is high, it has more than \(n/(2m)\)
neighbors. So some fixed \(y\) is the witness for a set of distinct
elements \(a\) of \(N(b)\) of size strictly greater than
\begin{equation}\label{eq:secondcount}
               \frac{n}{2ms}\ \ge\ \frac{n}{2m\,2^c}
                                  \ =\ \frac{(k-c)n}{H_c}.
\end{equation}
Fix such a \(y\), and consider a neighbor \(a\) witnessed by \(y\).
For \(i\in J\), the basis \(B-X+(Y_0-y+a)\) fails constraint \(i\)
exactly when
\[
               \psi_i(a)=h_i+\psi_i(X)-\psi_i(Y_0-y).
\]
The right side is fixed. Each such constraint excludes at most
\(n/H_c\) elements of \(A\), namely one label class, since \(\psi_i\)
is nonconstant there. At most \(k-c\) constraints remain. By the
strict count in \eqref{eq:secondcount} at least one candidate
remains. Choose it and put \(Y=Y_0-y+a\).

The exchange \((X,Y)\) is valid. Its size still handles \(C\), its
outgoing set still handles \(I\), and the last choice handles \(J\).
This gives a second feasible basis, completing the proof of
Theorem~\ref{th:main}.\hfill\(\square\)

\subsection{An example of the two choices}

To see why the order of the choices matters, take \(k=3\) and
\(n=384\). Let \(A=\{a_1,\ldots,a_n\}\) and
\(B=\{b_1,\ldots,b_n\}\) be disjoint. Let every \(n\)-set in
\(A\cup B\) be a basis, so that every exchange of equally sized sets
is valid. Put \(S=1+\cdots+n\). Use the following labelings and
forbidden sums.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Coordinate & Group & Label of \(a_j\) & Label of \(b_j\) & Forbidden sum\\
\midrule
\(1\) & \(\Z/2\Z\) & \(1\)&\(0\)&\(1\)\\
\(2\) & \(\Z\) & \(0\)&\(j\)&\(S-3\)\\
\(3\) & \(\Z\) & \(j\)&\(2j\)&\(2S-5\)\\
\bottomrule
\end{tabular}
\end{center}
The sums on \(B\) are \(0\), \(S\) and \(2S\), so \(B\) is feasible.
In the uniform matroid every element of \(A\) is a neighbor of every
element of \(B\), so every element of \(B\) is high. Every class of a
nonconstant labeling on either side has size one. The three
coordinates belong to \(C,I,J\), respectively. Thus \(c=1\),
\(H_1=64\), and the class size bound is \(n/H_1=6\).

The first coordinate rules out a single replacement but allows two,
so \(s=2\). Try removing \(b_1,b_2\) and inserting \(a_1,a_2\). The
last two sums are \(S-3\) and \(2S-3\). Only the second coordinate
fails. The incoming labels are all zero in the second coordinate, so
changing the incoming pair cannot repair it. Change the outgoing pair
to \(b_1,b_3\) instead. The second sum becomes \(S-4\), but now the
third is \(2S-5\), which is forbidden. Changing the incoming pair to
\(a_1,a_3\) raises the third sum to \(2S-4\) while leaving the first
two sums fixed. Thus \(B-\{b_1,b_3\}+\{a_1,a_3\}\) is another
feasible basis. In a general matroid each change must also preserve
independence. That is the role of Lemma~\ref{lem:vary}.

\section{Finding a feasible basis and testing a proposed bound}
\label{sec:optimal}

Theorem~\ref{th:main} has two algorithmic consequences. One concerns a
particular labeled matroid. The other concerns the optimal universal
bound \(\best(k)\), the best bound over all matroids and all choices of
groups.

\subsection{Searching near a given basis}

Return to the setting of Section~\ref{sec:problem}: a finite matroid
\(M\) on a set \(E\) with \(k\) labelings and forbidden values. Let
\(N=|E|\), and let \(A\) be a basis, of size \(r\). A set obtained
from \(A\) by replacing \(j\) elements has the form
\((A\setminus X)\cup Y\) with \(X\subseteq A\), \(Y\subseteq
E\setminus A\) and \(|X|=|Y|=j\). So there are at most
\[
            \sum_{j=0}^{\min\{\upper(k),r,N-r\}}
                  \binom rj\binom{N-r}j
\]
sets obtained from \(A\) by replacing at most \(\upper(k)\) elements.
Enumerate them, and for each test independence and the \(k\) sums. If
none is feasible, the theorem guarantees that no feasible basis
exists. For fixed \(k\) this uses polynomially many independence
queries, group additions and equality tests. We count these as oracle
operations. A bit complexity bound would also require a representation
of the groups. This is the search consequence anticipated in
\cite[Section~1]{GMO}. The exponent depends on \(k\).

The same search handles finite forbidden sets. If coordinate \(i\) has
a finite forbidden set \(F_i\) instead of a single value, introduce a
copy of its labeling for each value in \(F_i\). The same argument
applies with \(k\) replaced by \(\sum_i|F_i|\). If all forbidden sets
are empty the starting basis already works.

\subsection{Removing the groups from a search for counterexamples}

We now turn to the optimal universal bound \(\best(k)\). A
counterexample to the bound \(r-1\) is an instance in which some
basis is at distance at least \(r\) from every feasible basis. To
decide whether \(\best(k)\ge r\),
one would have to search over matroids, groups and labelings.
Theorem~\ref{th:test} removes the groups from this search.

For a subset \(T\) of a finite set \(E\), its \emph{incidence vector}
\(\ind_T\in\Z^E\) has entry one on \(T\) and zero elsewhere. The
\emph{integer span} of a collection of vectors consists of all their
integer linear combinations. The integer span of the empty collection
is \(\{0\}\).

In the theorem, think of the bases of color \(i\) as those meant to
violate constraint \(i\). Statement (ii) refers only to a matroid on
\(2r\) elements and a coloring of its bases. Statement (iii) says
that a counterexample can always be realized with small cyclic
groups.

\begin{samepage}
\begin{theorem}\label{th:test}
Let \(k,r\ge1\). The following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\best(k)\ge r\).
\item There is a rank-\(r\) matroid on a disjoint union of bases
\(E=A\mathbin{\dot\cup}B\) and a coloring of all bases other than \(B\)
with colors in \([k]\) such that, for each color \(i\),
\begin{equation}\label{eq:span}
       \ind_B\notin L_i,\qquad
       L_i=\spanZ\{\ind_T:T\text{ has color }i\}.
\end{equation}
\item There is a rank-\(r\) matroid on a disjoint union of two bases
\(A,B\) with \(k\) labelings for which \(B\) is uniquely feasible.
All forbidden values are zero. Each group is cyclic of prime-power
order at most \(2r^r\).
\end{enumerate}
\end{theorem}
\end{samepage}

Condition \eqref{eq:span} is necessary if a labeling is to keep
\(B\) feasible, as the first part of the proof shows. The theorem says
that it is also sufficient.

\begin{proof}
Assume (i). If every basis of every instance had a feasible basis at
distance at most \(r-1\), then \(r-1\) would be a universal bound and
\(\best(k)\le r-1\). So some instance with a feasible basis has a
basis at distance at least \(r\) from every feasible basis. Use
Lemma~\ref{lem:unique} to obtain two disjoint bases of which only one
is feasible. If their common size exceeds \(r\), retain exactly \(r\)
elements of the first basis and apply the second part of the lemma.
The rank is then \(r\). Write the resulting pair as \(A,B\).

Color each basis other than \(B\) by any one of the constraints it
violates. Suppose \(\ind_B=\sum_T z_T\ind_T\) for integers \(z_T\),
with all \(T\) in color \(i\). Summing the entries on both sides
gives \(r=r\sum_T z_T\), hence \(\sum_T z_T=1\). Consider the
homomorphism \(\Z^E\to G_i\) sending the unit vector at \(e\) to
\(\psi_i(e)\). It sends \(\ind_T\) to \(\psi_i(T)\), so it gives
\(\psi_i(B)=\sum_T z_T f_i=f_i\), a contradiction. Thus (ii) holds.

Now assume (ii). For each \(i\), label element \(e\) in coordinate
\(i\) by its unit vector modulo \(L_i\), in the group \(\Z^E/L_i\),
and forbid zero. The sum on a basis \(T\) is then the image of
\(\ind_T\). Every colored basis now violates its own constraint,
whereas \(B\) passes them all by \eqref{eq:span}. The groups
\(\Z^E/L_i\) need not be cyclic or small. It remains to replace each
quotient by a small cyclic group while keeping the image of \(\ind_B\)
nonzero.

Fix \(i\), put \(L=L_i\) and \(v=\ind_B\), and write \(W\) for the
rational span of \(L\), of dimension \(s\). Choose incidence vectors
\(v_1,\ldots,v_s\) of color \(i\) that form a rational basis of \(W\);
this is possible because such vectors span \(L\). Each has Euclidean
length \(\sqrt r\), as does \(v\). We seek a homomorphism \(\Z^E\to Z\)
to a cyclic group \(Z\) of prime-power order at most \(2r^r\) that
kills \(L\) but not \(v\). Its values on the unit vectors will serve
as the labels.

\emph{Case 1. \(v\notin W\).}
The columns \(v_1,\ldots,v_s,v\) are linearly independent, so
\(s+1\le2r\). Choose \(s+1\) coordinates on which the matrix with
these columns has nonzero determinant \(\Delta\). Replacing the last
column by a variable vector defines an integer linear form on \(\Z^E\).
It vanishes on \(v_1,\ldots,v_s\), hence on \(W\supseteq L\), and it
sends \(v\) to \(\Delta\). Hadamard's inequality bounds a determinant
by the product of the column lengths, so
\[
                 1\le|\Delta|\le r^{(s+1)/2}\le r^r
\]
because \(s+1\le 2r\). Reduce this form modulo the smallest power of
two greater than \(|\Delta|\). This gives the required map, including
when \(s=0\), where \(L=\{0\}\) and the modulus is \(2\).

\emph{Case 2. \(v\in W\).}
Then \(s\ge1\). Choose \(s\) coordinates for which the columns
\(v_1,\ldots,v_s\) have a nonzero minor \(\Delta\), and let \(\pi\)
project to them.
The projection is injective on \(W\), so \(\pi(v)\notin\pi(L)\).
The group \(\Z^s/\pi(L)\) is finite of order at most
\[
                 |\Delta|\le r^{s/2}\le r^r .
\]
Indeed, the projected columns generate a sublattice of index
\(|\Delta|\) contained in \(\pi(L)\). In a decomposition of this
finite abelian group into cyclic groups of prime-power order, some
factor has nonzero component of \(\pi(v)\). Project to that factor.

In either case the homomorphism kills \(L\) and does not kill \(v\).
Using its values on the unit vectors as labels proves (iii). Every
colored basis has sum zero in the coordinate of its color, and \(B\)
has a nonzero sum in every coordinate. Finally (iii) implies (i)
since the distance from \(A\) to the unique feasible basis \(B\) is
\(r\).
\end{proof}

\paragraph{Why integer coefficients matter.}
The span in \eqref{eq:span} must be taken with integer coefficients,
not rational ones. Return to the example in Section~\ref{sec:problem}
with \(A=\{a_1,a_2,a_3\}\) and \(B=\{b_1,b_2,b_3\}\). Color the bases
retaining one or three elements of \(A\) red and those retaining two
blue. The sum of the \(A\)-entries
of every red incidence vector is odd. If an integer combination of
red vectors gave \(\ind_B\), its coefficients would sum to one, so
its \(A\)-entries would have odd sum. But their sum in \(\ind_B\) is
zero. Rational coefficients give a different answer. Put
\(T_j=(B\setminus\{b_j\})\cup\{a_j\}\). The red bases satisfy
\[
               \ind_{T_1}+\ind_{T_2}+\ind_{T_3}-\ind_A=2\ind_B .
\]
Thus a rational span test would discard this example, in which only
\(B\) is feasible.

\begin{corollary}\label{cor:computable}
The optimal universal bound \(\best(k)\) is a computable function of
\(k\). It is unchanged if one allows only cyclic groups of prime-power
order and forbids zero in every coordinate. The prime may depend on
the coordinate.
\end{corollary}
\begin{proof}
Fix \(k\). For each \(r\) from \(1\) to \(\upper(k)\), enumerate all
families of subsets of a \(2r\)-element set. Keep those that satisfy
the independence axioms and have the two designated halves as bases.
For each such matroid, enumerate the colorings in
Theorem~\ref{th:test}(ii). Membership in an integer span
is decidable by integer row and column operations, for example using
Smith normal form. By Theorem~\ref{th:test}, the test succeeds at
\(r\) exactly when \(\best(k)\ge r\). Since
\(\best(k)\le\upper(k)\) by Theorem~\ref{th:main}, the largest \(r\)
passing the test is \(\best(k)\). The last assertion follows
from Theorem~\ref{th:test}(iii).
\end{proof}

\paragraph{A single rank suffices.}
For any proposed integer bound \(b\ge0\), failure means
\(\best(k)\ge b+1\). Thus only rank \(b+1\) is needed in
Theorem~\ref{th:test}, however large a counterexample might initially
be. In particular, Question~6.2 of \cite{GMO} at \(k=3\) asks whether
seven replacements always suffice. It is equivalent to excluding the
coloring in \eqref{eq:span} for every rank-eight matroid on sixteen
elements with complementary bases. The finite search is expensive and
this case remains unresolved here.

\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{abbrv}
\bibliography{references}
\end{document}